\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{balance}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Pair-local rigidity of generic quantum Gibbs states},pdfauthor={Mark Gladden},pdfsubject={CXS61-12p, fixed-input reproduced computer-assisted manuscript}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\spanR}{span_{\mathbb R}}

\newcommand{\R}{\mathbb R}

\newcommand{\id}{\operatorname{id}}
\newcommand{\Lcal}{\mathcal L}
\newcommand{\Dcal}{\mathcal D}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\commH}{\mathcal H_H}
\title{Pair-local rigidity of generic quantum Gibbs states}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{24 December 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Can strictly pair-supported Markovian noise preserve an interacting Gibbs state when the coherent control has the same locality? We present a computer-assisted rigidity result for open qubit chains. For each finite length $N\ge5$ and each fixed inverse temperature $\beta>0$, a generic inhomogeneous nearest-neighbor Hamiltonian has only its own commutator in the kernel of the complete space of pair-local Hermiticity-preserving, trace-annihilating maps. Three boundary-aware finite-window certificates, of orders 923, 959, and 995, supply the computational premise; separate analytic embeddings and overlap consistency extend it to every finite length. A stationary pair-local GKSL generator consequently has no dissipation. Separately, five four-site auxiliary-observable CP-local-passivity certificates, for four distinct Gibbs states, exclude positive noise despite large indefinite stationary kernels. Their margins give local residual, budgeted stationary-error, and sustained-residence bounds. At $\beta=3/10$, one protected core persists in an arbitrary finite exterior coupled only through its two outer halo sites, with total boundary perturbation norm at most $10^{-12}$. The linear theorem is generic; the four-site certificates concern only the listed targets and suitable neighborhoods. Independent fixed-input implementations reproduced the three rank minors, five cone cases, and four rational energy controls, and rechecked the embedding estimate.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize Computer-assisted research manuscript. Fixed-input reproduction completed; see Section~\ref{sec:verification}.\end{center}
\vspace{0.6em}]

\section{Introduction}\label{sec:intro}
Local couplings to an environment are often used to prepare thermal states. For an interacting quantum Hamiltonian, however, locality of the target Hamiltonian does not by itself supply a generator with the same strict support. We ask an exact finite-volume question: which pair-local linear maps annihilate a specified nearest-neighbor Gibbs state? The answer distinguishes a stationary state from a state that can be reached dissipatively, and strict pair support from decaying spatial tails.

Stationarity as an inverse problem is established. Bairey et al.~\cite{bairey} formulate local homogeneous constraints and stitch recovered coefficients across overlapping patches. Da Silva Souza and Iemini~\cite{souza} explicitly use a nullspace to test the feasibility of a generator ansatz. Analytic witness arguments for generic reconstruction also have direct precedents, including Qi and Ranard~\cite{qi}. The specific burden here is to show maximal rank on the nearest-neighbor \emph{Gibbs manifold}, with every crossing-bond direction included, and to transfer a finite list of witnesses to all finite chain lengths.

Our first result addresses that burden at interaction range two, conditional on three independently reproduced computer-assisted certificates. A five-site observation core has 924 intrinsic map coordinates when isolated, 960 at an end, and 996 in the bulk. The known Hamiltonian commutator forces one null direction. The certificates establish that this is the entire kernel at one target for each geometry. For each window of a larger chain, its witness can be embedded separately to prove that the corresponding analytic minor is not identically zero. Generic maximal rank then holds for all windows simultaneously. Overlap consistency identifies their proportionality factors, yielding a global map identity.

The second result uses positivity instead of maximal rank. On four qubits, 696 map coordinates cannot be determined by 255 traceless state equations. Nonetheless, four explicit Gibbs states admit five four-site observables whose drift is positive for all noise acting on the observed core and zero for all allowed coherent controls. These are simultaneous auxiliary-observable CP-local-passivity certificates in the sense of Alhambra et al.~\cite{alhambra}; the passivity criterion itself is prior art. Their content is the concrete Gibbs construction, boundary coverage, and validated positive margins.

The two mechanisms have different quantifiers. The linear result holds on an open dense full-measure subset for each fixed $N$ and $\beta$. The four-site result concerns five target/core configurations and suitable neighborhoods, not generic four-site Gibbs states. Quantitative error bounds require an explicit strength budget and nonzero active noise. Neither mechanism excludes arbitrary global coherent control, auxiliary-system protocols, stopped preparation, or quasi-local generators. Section~\ref{sec:model} fixes those distinctions before the proofs.

\section{Model and exact scope}\label{sec:model}
Consider an open chain of $N$ qubits with
\begin{equation}\label{eq:H}
\begin{aligned}
H&=\sum_{j=1}^N\sum_{a=1}^3 h_j^a\sigma_j^a
 +\sum_{j=1}^{N-1}\sum_{a,b=1}^3 J_j^{ab}\sigma_j^a\sigma_{j+1}^b,\\
\rho_\beta(H)&=\frac{e^{-\beta H}}{\Tr e^{-\beta H}},\qquad \beta>0.
\end{aligned}
\end{equation}
All coefficients are independent real parameters. An additive scalar in $H$ has no effect and is omitted. ``Generic'' means an open dense set with a Lebesgue-null complement in this full $12N-9$ dimensional space. The set may depend on $N$ and $\beta$. A lower-dimensional family, such as translation-invariant or commuting Hamiltonians, need not inherit the conclusion.

Let $V_2$ be the real vector space of Hermiticity-preserving, trace-annihilating maps expressible as sums of maps on single sites or adjacent pairs, tensored with the identity superoperator elsewhere. Trace annihilation means $\Tr\Lcal(X)=0$ for every $X$, equivalently $\Lcal^\dagger(I)=0$. Positivity is not imposed on $V_2$. Write
\begin{equation}\label{eq:comm}
\commH(X)=-i[H,X],\qquad \commH^\dagger(Q)=i[H,Q].
\end{equation}
The physical generators considered are
\begin{equation}\label{eq:gksl}
\begin{aligned}
\Lcal&=-i[K,\cdot]+\sum_\alpha\Dcal_{A_\alpha},\\
\Dcal_A(X)&=AXA^\dagger-\tfrac12\{A^\dagger A,X\},
\end{aligned}
\end{equation}
where $K$ is a sum of single-site and adjacent-pair terms, and \emph{each} jump $A_\alpha$ is supported inside one adjacent pair. Single-site jumps are included. Rates are absorbed into the jumps. A jump that is a sum over many pairs is not automatically allowed: its dissipator generally contains cross-pair terms. Arbitrary complex coefficients, overlapping bath supports, and cancellations among bath contributions are permitted. Detailed balance and stationarity of individual bath terms are not assumed.

Pauli strings have operator norm one and normalized Hilbert--Schmidt norm one. We use the trace norm $\norm{X}_1$ without a factor of one half. For a contiguous core $W$, let $W^+$ add the available single-site halo on each side. Restriction of $\Lcal^\dagger$ to observables in $W$ has outputs supported in $W^+$. Five-site observation support can therefore require seven-site state data.

\section{Intrinsic coordinates and boundary windows}\label{sec:coordinates}
The representation of a local generator as a sum over baths is redundant. To remove that ambiguity, represent the Heisenberg adjoint $\Lcal^\dagger$ by real matrices in the one-site Pauli basis $(I,X,Y,Z)$. Let $E_{\mu\nu}$ denote a matrix unit and set
\begin{equation}\label{eq:basis}
\begin{aligned}
T&=I_4,\\
\mathcal A&=\{E_{\mu\nu}:\mu=0,1,2,3;\ \nu=1,2,3\},\\
\mathcal B&=\{E_{a0}:a=1,2,3\}.
\end{aligned}
\end{equation}
These $1+12+3$ matrices form a basis for one-site adjoint maps. An $A$ factor annihilates the identity input; a $B$ factor sends it to a traceless Pauli. Tensor strings containing only $T$ and $B$ have distinct actions on the global identity. The condition $\Lcal^\dagger(I)=0$ therefore eliminates every canonical tensor string containing only $T$ and $B$. The remaining pair-local strings consist of one-site $A$ factors and, on each bond,
\begin{equation}\label{eq:bondbasis}
\mathcal A\otimes\mathcal A,\qquad
\mathcal A\otimes\mathcal B,\qquad
\mathcal B\otimes\mathcal A.
\end{equation}
There are $144+36+36=216$ intrinsically two-site coordinates. Consequently,
\begin{equation}\label{eq:dimension}
\dim V_2=12N+216(N-1)=228N-216.
\end{equation}

Let $P_W\Lcal$ denote the restriction of $\Lcal^\dagger$ to observables supported on $W$, with the full operator-valued output retained. Let $U_W=P_W V_2$. Every internal coordinate survives. On a crossing bond, an $A$ on the halo annihilates its identity input. The additional surviving coordinates have $A$ on the core and $B$ on the halo, giving 36 per boundary. For $w=|W|$ and $b\in\{0,1,2\}$ available halos,
\begin{equation}\label{eq:windowdimension}
\dim U_W=228w-216+36b.
\end{equation}
Figure~\ref{fig:windows} shows the three geometries used below. Ignoring crossing bonds would omit 72 bulk coordinates.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figure1_windows.pdf}
\caption{Five-site observation cores (blue) and state-data halos (orange). Each crossing boundary contributes 36 intrinsic map coordinates. The corresponding maximal minors have orders 923, 959, and 995. A reflected end witness handles the opposite end; a disconnected embedding witnesses a single minor, not global rigidity.}\label{fig:windows}
\end{figure}

\begin{lemma}[Structural injectivity]\label{lem:injectivity}
A map in $V_2$ is determined by its adjoint action on all single-site and adjacent-pair observables.
\end{lemma}
\begin{proof}
Dual functionals for the basis~\eqref{eq:basis} are
\begin{equation}\label{eq:dualbasis}
\begin{aligned}
\ell_T(M)&=M_{00},&\ell_{B_a}(M)&=M_{a0},\\
\ell_{A_{\mu\nu}}(M)&=M_{\mu\nu}-\delta_{\mu\nu}M_{00}
&& (\nu\ne0).
\end{aligned}
\end{equation}
Tensor products of these functionals extract every canonical coefficient. Each matrix-entry query has nonidentity Pauli input only at its $A$ sites, which lie within one adjacent pair. If the adjoint vanishes on all those inputs, all extracted coefficients vanish.
\end{proof}

For the Pauli basis $\{P_s\}$ on $W$, define
\begin{equation}\label{eq:gamma}
\Gamma_{W,\rho}(u)_s=\Tr[\rho\,u(P_s)],\qquad u\in U_W.
\end{equation}
The identity row is zero. Stationarity implies $\Gamma_{W,\rho}(P_W\Lcal)=0$, and the known vector $h_W=P_W\commH$ lies in this kernel. When $h_W\ne0$, maximal rank is $\dim U_W-1$. Only $\rho_{W^+}$ enters the matrix.

\section{From three witnesses to every finite length}\label{sec:rigidity}
\subsection{The finite computational premise}
The preserved evidence contains integer Hamiltonians at $\beta_0=3/10$ on five, six, and seven sites, selected minor indices, and certificates for the geometries in Table~\ref{tab:rank}. The five-site input belongs to the Original stage; the two boundary-aware extensions belong to DRE1. Their coefficients are explicit data, not a dependence on a pseudorandom seed.

\begin{table}[tb]
\centering\small
\caption{Maximal-rank certificates. $d=\dim U_W$. Residual bounds use the Original/DRE1 inverse certificates; the last column records the new fixed-input Arb replay. All three determinant enclosures exclude zero.}\label{tab:rank}
\begin{tabular}{lrrrr}
\toprule
Geometry & $N$ & $d-1$ & Residual bound & Arb\\
\midrule
Isolated & 5 & 923 & $<0.00081$ & pass\\
End & 6 & 959 & $<0.000506$ & pass\\
Bulk & 7 & 995 & $<0.003846$ & pass\\
\bottomrule
\end{tabular}
\end{table}

The Original/DRE1 method computes integer Pauli coefficients of a Taylor polynomial for $e^{-\beta_0 H}$. At six and seven sites, degree 300 gives coefficient errors below $4\times10^{-60}$ after normalization. For a selected square matrix $A$ and a binary64 candidate inverse $B$, a rigorous error budget bounds $\norm{I-BA}_\infty<1$. The budget includes dot-product rounding, exact-ratio conversion, the Taylor tail, and slack. Its conclusion is nonsingularity of the true Gibbs minor, rather than a thresholded floating rank.

DRE2 encloses the Gibbs state using Arb matrix exponentials and checks the same minor orders by validated transposed solves at 160-bit precision. This route is independent of the earlier Taylor coefficients and floating inverse, but shares the window-index construction. That earlier arithmetic cross-check was not independent of the indexing code. The December replay rebuilds the map from physical Pauli actions and separately validates all three unchanged minors and trace-dual norm ceilings. Appendix~\ref{app:arithmetic} and Section~\ref{sec:verification} state the trust boundary.

\begin{theorem}[Generic pair-local rigidity]\label{thm:rigidity}
Assume the three finite maximal-rank certificates in Table~\ref{tab:rank}, with the arithmetic guarantees stated in Section~\ref{sec:verification}. For each finite $N\ge5$ and each fixed $\beta>0$, there is an open dense full-measure set of Hamiltonians~\eqref{eq:H} such that
\begin{equation}\label{eq:main}
\{\Lcal\in V_2:\Lcal(\rho_\beta(H))=0\}
=\spanR\{\commH\}.
\end{equation}
\end{theorem}

\subsection{Separate embeddings}
Fix $N$ and $\beta$. For each length-five window $W$, choose the appropriate isolated, end, or bulk minor. On $W^+$ place the associated witness Hamiltonian scaled by $\beta_0/\beta$. Disconnect it from spectators and give those spectators any decoupled Hamiltonian. The Gibbs state factors, reproducing the finite witness marginal and the selected nonzero minor.

Every entry of~\eqref{eq:gamma} is real analytic in the full Hamiltonian coefficients: finite-dimensional matrix exponentiation is analytic and the partition function is positive. Thus each selected minor is a nontrivial real-analytic function. Its nonzero locus is open, dense, and full measure. There are finitely many windows, so the intersection of their nonzero loci has those same properties. Intersect also with the set where every onsite field $(h_j^1,h_j^2,h_j^3)$ is nonzero.

The embeddings need not use a common disconnected Hamiltonian. A disconnected chain has independent block commutators and is generally not rigid. Here it proves nonidentity of \emph{one} analytic minor at a time. The finite intersection argument then produces simultaneous maximal rank in the full parameter family. At $N=5$ the isolated certificate suffices; at $N=6$ only the two end types are needed.

\subsection{Overlap consistency}
For a Hamiltonian in that generic intersection and a stationary $\Lcal\in V_2$, maximal rank gives
\begin{equation}\label{eq:alpha}
P_W\Lcal=\alpha_W P_W\commH
\end{equation}
for each five-site window, with real $\alpha_W$. Adjacent windows overlap in four sites. Choose an overlap site $j$ and a one-site Pauli $Q_j$ that does not commute with its nonzero onsite field. The one-site component of $[H,Q_j]$ is then nonzero; genuinely two-site components cannot cancel it. Evaluating both restrictions on $Q_j$ gives
\begin{equation}\label{eq:glue}
(\alpha_W-\alpha_{W'})i[H,Q_j]=0,
\end{equation}
so the factors agree. All windows share a common $\alpha$. Their union covers every single-site and adjacent-pair observable. Lemma~\ref{lem:injectivity} therefore implies $\Lcal=\alpha\commH$. The reverse inclusion follows from $[H,\rho_\beta(H)]=0$, proving Theorem~\ref{thm:rigidity}.

\begin{corollary}[No stationary pair-local dissipation]\label{cor:physical}
Under the hypotheses of Theorem~\ref{thm:rigidity}, a generator~\eqref{eq:gksl} fixing the Gibbs state has zero dissipative strength. It cannot attract every initial state to that Gibbs state.
\end{corollary}
\begin{proof}
For a $d$-dimensional Hilbert space,
\begin{equation}\label{eq:supertrace}
-d^{-2}\Tr_{\rm super}\Dcal_A
=\frac{\Tr(A^\dagger A)}{d}
 -\left|\frac{\Tr A}{d}\right|^2.
\end{equation}
This is the sum of squared traceless coefficients of $A$ in a normalized operator basis. Commutators have zero supertrace. If $\Lcal$ is a commutator, the nonnegative sum~\eqref{eq:supertrace} over all jumps is zero, so every jump is scalar and contributes no dissipation. Unitary evolution cannot contract all initial states to one mixed state.
\end{proof}

At $N=4$, Eq.~\eqref{eq:dimension} gives 696 coordinates and at most 255 independent traceless stationarity equations. The linear kernel has dimension at least 441. Thus the lower endpoint $N=5$ is the first size at which the stated one-dimensional-kernel conclusion is dimensionally possible. This fact does not decide positive-generator feasibility at four sites.

\section{Local noise and auxiliary passivity}\label{sec:passivity}
\subsection{An intrinsic noise functional}
For a core $W$, expand each pair-supported jump in global Pauli strings, $A_\alpha=\sum_s a_{\alpha,s}P_s$, and define
\begin{equation}\label{eq:nu}
\nu_W(\Lcal)=\sum_\alpha\sum_{s:\,\supp P_s\cap W\ne\varnothing}
|a_{\alpha,s}|^2.
\end{equation}
This measures noise strength, not a state-dependent jump-count activity. It is independent of the chosen local representation. Indeed, if $\iota_W$ embeds a core observable and $E_{W^c}$ is normalized partial trace over its complement, then
\begin{equation}\label{eq:compressed}
\nu_W(\Lcal)=-4^{-|W|}\Tr_{\rm super}
\big(E_{W^c}\Lcal^\dagger\iota_W\big).
\end{equation}
To see this, expand a jump in exterior Paulis. Compression against the maximally mixed exterior sums the dissipators of its interior coefficient operators. Equation~\eqref{eq:supertrace} removes their identity coefficients. The compressed coherent term is a commutator and has zero supertrace. Equation~\eqref{eq:compressed} also defines a linear functional on all of $V_2$, although nonnegativity then need not hold. Normalized supertrace is an established dissipation diagnostic, used operationally by Cai~\cite{cai}; our use is its local compression at a prescribed target.

\subsection{Five-site trace-dual observables}
On the generic set in Theorem~\ref{thm:rigidity}, the functional~\eqref{eq:compressed} vanishes on the kernel $\R h_W$. Finite-dimensional row-space duality supplies a Hermitian $Q_W$ supported on $W$ such that
\begin{equation}\label{eq:tracedual}
\Tr(\rho_\beta\Lcal^\dagger Q_W)=\nu_W(\Lcal)
\quad\text{for every }\Lcal\in V_2.
\end{equation}
This is a corollary of maximal rank, not a new genericity principle. The stored trace-dual solutions have operator-norm upper bounds $1{,}422{,}855$, $65{,}150{,}165$, and $101{,}414{,}724$ for the isolated, end, and bulk cases. These bounds describe particular selected-minor solutions. They neither lower-bound optimal witness norms nor justify well-conditioned practical diagnostics.

\subsection{Four-site cone separation}
A smaller observable can suffice if only the positive cone matters. Seek a Hermitian $Q$ supported on $W$ with
\begin{equation}\label{eq:coherent}
\Tr(\rho\,i[K,Q])=0
\quad\text{for every pair-local }K,
\end{equation}
and a positive margin against every pair-supported dissipator. For the traceless Pauli basis $F_1,\ldots,F_{15}$ on a pair $e$, define
\begin{equation}\label{eq:gram}
(G_e(Q))_{ab}=\Tr\rho\left(F_aQF_b-
\tfrac12\{F_aF_b,Q\}\right).
\end{equation}
This matrix is Hermitian by adjunction and cyclicity of trace. For $A=\sum_b c_bF_b$, the drift is $c^\dagger G_e(Q)c$. Requiring $G_e\succeq\mu I$ on its active coordinates, together with~\eqref{eq:coherent}, gives
\begin{equation}\label{eq:cone}
\Tr(\rho\Lcal^\dagger Q)\ge\mu\nu_W(\Lcal),
\qquad \norm{Q}_\infty\le q.
\end{equation}

On a pair internal to $W$, all 15 traceless coordinates are active. On a crossing pair, 12 act nontrivially on the core and three act only on the halo. Those inactive rows and their mixed entries vanish \emph{exactly}, not by numerical truncation. If $F_a$ is halo-only, it commutes with $Q$, and
\begin{equation}\label{eq:halo}
(G_e)_{ab}=\tfrac12\Tr\rho[Q,F_aF_b]=0.
\end{equation}
The product is a complex phase times a covered Hermitian pair Pauli, so~\eqref{eq:coherent} applies even to anticommuting factors. An identity component in a jump contributes only an additional local coherent term beyond its traceless dissipator, and is removed by the same constraint. Thus complex, scalar-containing, and halo-containing jumps are all covered.

\subsection{Direct relation to CP-local passivity}
Fix one allowed adjacent pair. For any CPTP channel $\mathcal E(X)=\sum_j A_jXA_j^\dagger$ supported on that pair and identity elsewhere, $\sum_jA_j^\dagger A_j=I$ gives
\begin{equation}\label{eq:channel}
\mathcal E-\id=\sum_j\Dcal_{A_j}.
\end{equation}
Hence Eq.~\eqref{eq:cone} implies
$\Tr[Q\mathcal E(\rho)]\ge\Tr(Q\rho)$ separately for every CPTP channel supported on a single allowed adjacent pair. Conversely, passivity for each such pair applied to $e^{t\Dcal_A}$ and both signs of pair-supported unitary generators yields the nonnegative infinitesimal constraints. This is a statement at the fixed initial state $\rho$, not passivity under an arbitrary sequence of overlapping pair channels after the state has changed. The relation to Alhambra et al.'s semidefinite characterization~\cite{alhambra} is exact, not an analogy. The strict active-noise margin and the simultaneous compact observable for these Gibbs targets are the extra quantitative construction. The auxiliary observable $Q$ need not equal the physical Hamiltonian $H$.

\section{Five explicit four-site certificates}\label{sec:examples}
\begin{proposition}[Auxiliary-passivity certificates]\label{prop:five}
Under the reproduced validated arithmetic certificates described in Section~\ref{sec:verification}, each row of Table~\ref{tab:cones} has an exact four-site Hermitian observable satisfying Eq.~\eqref{eq:cone} for all generators~\eqref{eq:gksl}. The Hamiltonians and dyadic seeds are the explicit data in the accompanying evidence package.
\end{proposition}

\begin{table}[tb]
\centering\small
\caption{Five reproduced core certificates for four distinct Gibbs states. Sites are one-based; $q$ is a conservative operator-norm upper bound. The displayed decimals are exact declared rational bounds, not optimizer estimates.}\label{tab:cones}
\begin{tabular}{lcccrr}
\toprule
Case & $N$ & $\beta$ & Core & $\mu$ & $q$\\
\midrule
isolated4 & 4 & $3/10$ & 1--4 & 0.0039 & 1.98\\
warm4 & 4 & $1/10$ & 1--4 & 0.000044 & 2.06\\
left5 & 5 & $3/10$ & 1--4 & 0.0011 & 2.20\\
right5 & 5 & $3/10$ & 2--5 & 0.00115 & 1.75\\
bulk6 & 6 & $3/10$ & 2--5 & 0.00064 & 2.37\\
\bottomrule
\end{tabular}
\end{table}

The two four-site cases use one common integer Hamiltonian at two distinct temperatures. The left5 and right5 cases have the same Hamiltonian and inverse temperature, hence the same Gibbs state, with different cores and witnesses. Bulk6 uses the DRE1 six-site Hamiltonian with a four-site interior core. Thus the table contains four distinct Gibbs targets and five target/core configurations. The saved Hamiltonian and temperature identify a target; its core and dyadic seed identify the certificate construction. Figure~\ref{fig:margins} displays their normalized residual factors.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figure2_margins.pdf}
\caption{Certified residual factors $\mu/q$ from Table~\ref{tab:cones}, on a logarithmic axis. These lower-bound the core trace-norm stationarity residual per active noise strength, not optimized constants or a generic temperature curve. Point annotations are rounded approximations; the declared rational bounds are in Table~\ref{tab:cones}. The first two cases share a Hamiltonian at different temperatures; left5 and right5 share the same Gibbs state.}\label{fig:margins}
\end{figure}

\subsection{Exact observables behind the interval data}
Let $q_0$ be the exact dyadic seed in the saved input, expanded in the 256 Pauli strings of the core. Enumerate the distinct coherent Pauli directions that can fail to commute with a core observable. There are 39, 48, and 57 for the isolated-four, end-five, and bulk-six geometries. Define
\begin{equation}\label{eq:C}
(C_{\rm full})_{ps}=\Tr(\rho\,i[P_p,Q_s]).
\end{equation}
The projected physical Hamiltonian gives an exact row relation $\sum_p h_p(C_{\rm full})_{ps}=0$. The historical result specifies one omitted row $p_0$ with $h_{p_0}\ne0$. Delete it to obtain $C$, with respectively $r=38,47,56$ rows. For the selected list of Pauli-coordinate indices $J$ recorded in that result, put $A=C[:,J]$. Nonsingularity of $A$ defines the exact coefficient vector
\begin{equation}\label{eq:qexact}
q_* = q_0-\operatorname{embed}_{J}(A^{-1}Cq_0).
\end{equation}
Thus $Cq_*=0$ algebraically, and the omitted row vanishes by the Hamiltonian relation. The exact $Q$ is the Pauli expansion of $q_*$, not a rounded interval midpoint.

The identity coordinate is \emph{unchanged}, not zero. All five stored seeds have small nonzero dyadic identity coefficients, and none of the saved pivot lists contains that coordinate. It contributes no drift, but is included in the historical norm bound. For example, bulk6 retains identity coefficient
\begin{equation}\label{eq:identity}
\frac{2310261298268877}{40564819207303340847894502572032}.
\end{equation}
We do not replace it by zero or assign the unchanged certificate to a modified observable.

The independent replay encloses the true Gibbs state at 192-bit Arb precision and uses the frozen $J$ in a validated solve to enclose Eq.~\eqref{eq:qexact}. Strictly positive complex Hermitian interval LDL pivots prove the original active Gram inequalities and $qI\pm Q\succ0$. Residual intervals containing zero are consistency diagnostics; they do not establish exact coherent equality or Hermiticity. Those follow from the algebra above. Appendix~\ref{app:cone} records further verification details.

\subsection{What positivity excludes}
For isolated4 and warm4 the core is the whole system, so $\nu_W$ is total noise. A stationary covered generator has no dissipative part, although its coherent Hamiltonian need not be unique. For left5 and right5, the two cores together see every nonidentity jump component. Adding their observables yields
\begin{equation}\label{eq:sum}
\begin{aligned}
\Tr[\rho\Lcal^\dagger(Q_L+Q_R)]&\ge0.0011\,\nu_{\rm total}(\Lcal),\\
\norm{Q_L+Q_R}_\infty&\le3.95.
\end{aligned}
\end{equation}
The single bulk6 witness excludes noise touching sites 2--5. This single witness does not exclude noise confined to the outer sites; it does not establish that a nonzero stationary exterior-only dissipator exists.

A four-site bulk restriction has $\dim U_W=768$ and at most 255 nontrivial stationarity equations, leaving at least 513 linear null directions. Along with the isolated lower bound 441, this shows why Proposition~\ref{prop:five} cannot be inferred from a one-dimensional linear kernel. The excluded set is the positive-noise cone, not every indefinite stationary map.

Strict margins and correction-block invertibility persist for appropriate nearby Gibbs targets with the corresponding coherent dependency and an adapted witness. They do not promote four Gibbs targets with five core certificates to an open dense or full-measure theorem. Failed exploratory optimizations at other cores and temperatures are likewise not infeasibility proofs.

\subsection{Physical energy extraction remains possible}
The stored audit supplies rational complex pair jumps, with coefficient denominator $2^{20}$, whose physical-energy drift is negative at the exact target. The certified upper bounds are $-0.10$ for isolated4, warm4, and left5, and $-0.30$ for bulk6. Their pairs are respectively 1--2, 1--2, 1--2, and 4--5. There is no separate stored right5 energy control. The December replay read these saved integer numerators, denominator, and pair supports directly and certified all four original bounds in a dense Gibbs-state trace, without eigenvector selection.

For these four cases, the channel $e^{t\Dcal_A}$ lowers $\Tr(H\rho)$ for sufficiently small positive $t$. Physical-$H$ CP-local passivity therefore does not explain their obstruction. Auxiliary-$Q$ CP-local passivity still does; energy extraction is not a separation from that mathematical framework. The historical inputs are unchanged in the new energy checks.

\section{Residual and residence bounds}\label{sec:bounds}
Fix a target $\rho$ and a witness $(Q,\mu,q)$ satisfying Eq.~\eqref{eq:cone}. For a pair-local generator $\Lcal_0$ choose a local decomposition of its coherent and jump terms and a valid budget
\begin{equation}\label{eq:J}
J_W=2\sum_{e:e\cap W\ne\varnothing}\norm{K_e}_\infty
 +2\sum_{\alpha:S_\alpha\cap W\ne\varnothing}\norm{A_\alpha}_\infty^2.
\end{equation}
Single-site terms can be included in these sums. Then $\Lcal_0^\dagger Q$ is supported in $W^+$ and has norm at most $qJ_W$. Unlike $\nu_W$, this convenient upper budget depends on the chosen representation.

Allow a further linear correction $T$, which need not be pair-local or separately GKSL. For a state $\sigma$, set
\begin{equation}\label{eq:errors}
\begin{aligned}
\epsilon&=\norm{\sigma_{W^+}-\rho_{W^+}}_1,\\
r&=\norm{\Tr_{W^c}[(\Lcal_0+T)(\sigma)]}_1,\\
t_W(Q)&=\norm{T^\dagger Q}_\infty/q.
\end{aligned}
\end{equation}
Trace/operator-norm duality gives
\begin{equation}\label{eq:budgetbound}
\boxed{\mu\nu_W(\Lcal_0)\le q\,[J_W\epsilon+r+t_W(Q)].}
\end{equation}
Indeed, subtract the drift of $Q$ at $\sigma$ from its drift at $\rho$, bound that difference by $qJ_W\epsilon$, and separate the residual and correction terms. For $T=0$ and stationary $\sigma$, this implies
\begin{equation}\label{eq:errorfloor}
\epsilon\ge\frac{\mu}{q}\frac{\nu_W(\Lcal_0)}{J_W},\qquad J_W>0.
\end{equation}
For exact stationarity of the target under $\Lcal_0+T$, it instead implies $\norm{T^\dagger Q}_\infty\ge\mu\nu_W(\Lcal_0)$. This is a bound on the correction's action on one observable. It is not a universal minimum interaction range. An unrestricted coherent control must enter $T$, rather than being silently included in the pair-local part.

For isolated4,
\begin{equation}\label{eq:ratio}
\begin{aligned}
\frac{\mu}{q}&=\frac{0.0039}{1.98}=\frac{13}{6600},\\
\norm{\Lcal(\rho)}_1&\ge\frac{13}{6600}\nu_{\rm total}(\Lcal).
\end{aligned}
\end{equation}
The same factor enters Eq.~\eqref{eq:errorfloor}. It is a conservative certified factor, not an optimal, rate-independent approximation floor. The ratio $\nu_W/J_W$ can become small, so exact rigidity alone does not yield a uniform error lower bound.

For an evolving state, suppose a time-dependent pair-local generator has $\nu_W(t)\ge\gamma>0$ and $J_W(t)\le J$, and the state remains in an $\epsilon$ tube around the same target marginal on $W^+$. If $\mu\gamma>qJ\epsilon$, then
\begin{equation}\label{eq:residence}
T_{\rm residence}\le\frac{2q\epsilon}{\mu\gamma-qJ\epsilon}.
\end{equation}
At each time the drift of $\langle Q\rangle$ is at least the positive denominator, while tube membership confines that expectation to an interval of width $2q\epsilon$. Integration proves the bound. It concerns sustained residence under active noise, not a mixing-time lower bound or a restriction on stopping the dynamics after preparation.

\section{A protected core in an arbitrary finite exterior}\label{sec:embedding}
Place the bulk6 Hamiltonian on a six-site block $B$ and let its four interior sites form $W$. The first and sixth sites of $B$ are the outer halo. Let $H_{\rm out}$ be any finite exterior Hamiltonian supported outside $B$. Couple the exterior to $B$ only through those halo sites, with total boundary perturbation $V$ acting trivially on $W$. At $\beta=3/10$, assume
\begin{equation}\label{eq:V}
\norm{V}_\infty\le10^{-12}.
\end{equation}
Here $V$ is the total boundary perturbation, not an allowance of $10^{-12}$ for each of many terms. Interpolation of the global Gibbs state and Schatten H\"older imply
\begin{equation}\label{eq:gibbsperturb}
\norm{\rho'_B-\rho_B}_1\le2\beta\norm{V}_\infty\le6\times10^{-13}.
\end{equation}
The bound does not depend on exterior dimension or $\norm{H_{\rm out}}$. Its proof is given in Appendix~\ref{app:embedding}.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figure3_protected_core.pdf}
\caption{Protected core in the bulk6 block. The exterior couples only through halo sites 1 and 6 (orange), so its boundary perturbation acts trivially on sites 2--5 (blue). The two dashed links share one total norm budget. The exterior is arbitrary and finite; only this core is protected.}\label{fig:protected}
\end{figure}

Terms outside $B$, including its boundary interactions, commute with every core observable. The projected $H_B$ therefore retains the exact coherent row dependency at $\rho'_B$, a property that need not hold for an arbitrary perturbed density matrix. With the reproduced inverse bound $\norm{A^{-1}}_\infty<2668$ and Pauli coefficient $\ell^1$ bound $L<12.1$, an adapted exact witness can be constructed by another coherent correction.

At the conservative marginal radius $10^{-12}$, scalar rational estimates give correction $\ell^1$ norm below $0.000003617$ and Gram loss below $0.000108471$. The residual margin is greater than $0.000531529$ and the witness norm is below $2.370003617$. Thus the rounded statement is
\begin{equation}\label{eq:embedmargin}
\mu\ge0.0005,\qquad \norm{Q}_\infty\le2.38.
\end{equation}
No stationary covered generator can then have noise acting on $W$. This is an existence and stability construction with extremely weak links. It gives neither all-site noise exclusion in a long chain nor a typical-chain thermodynamic-limit rate law.

\section{Relation to previous work}\label{sec:priorart}
The mathematical ingredients and the claims they support should be separated. Bairey et al.'s local stationarity equations and overlap stitching~\cite{bairey}, the nullspace feasibility interpretation of da Silva Souza and Iemini~\cite{souza}, and Qi and Ranard's analytic-witness genericity method~\cite{qi} directly precede the first proof. The specific retained contribution is the boundary-complete Gibbs witness menu and its all-finite-length transfer. A generic reconstruction statement over dynamics does not by itself prove maximal rank on the constrained family of nearest-neighbor Gibbs states.

Tupkary et al.~\cite{tupkary} already optimize positive Kossakowski matrices at fixed trace and use dual feasible bounds. Their Eq.~(37) constrains diagonal energy-basis action in a weak-coupling thermalization limit for a designated bath subsystem. Our exact full-state stationarity condition and individually pair-supported overlapping jumps differ from that setting. Neither fixed-trace normalization nor SDP no-go reasoning is claimed as new here.

Sarma et al.~\cite{sarma}, in version 2, include leading coherences in Sec.~V.3, a trace-distance lower bound in Sec.~VI.1 and Appendix~C, and all-qubit bath attachment in Sec.~VII.3. Their full-matrix Eq.~(38) matches the Lindblad correction on the leading state to a microscopic Redfield correction, generally not to zero. Their Eq.~(32) also permits operators on an entire bath-connected subsystem; in the all-qubit example that subsystem is the whole chain. These target and support distinctions matter. Describing that work as population-only or boundary-only would be incorrect, and residual-based quantitative error bounds are established prior art.

Alhambra et al.~\cite{alhambra}, Theorem~1 and Appendix~A.1, supply the direct semidefinite CP-local-passivity criterion and robustness antecedent. Section~\ref{sec:passivity} makes its relation to our auxiliary observable explicit. Cai's normalized-supertrace diagnostic~\cite{cai} has a different operational objective: detecting dissipation from black-box evolution under strength and locality assumptions. The large norms of our trace-dual examples preclude importing its optimal detection interpretation.

Guo et al.~\cite{guo}, Secs.~3.1--3.2, give a direct target-state Lindbladian design framework. Their general construction is generically nonlocal. Their local construction applies to Gibbs targets whose negative logarithm is a sum of commuting local operators, including stabilizer Hamiltonians. Its assumption concerns the target's commuting local structure, not merely a special choice of Lindblad jumps. This established inverse-design program does not supply a strictly pair-supported generator for a generic noncommuting nearest-neighbor Gibbs target.

Chen, Kastoryano, and Gily\'en~\cite{chen} construct an exact noncommutative Gibbs sampler. For spatially local Hamiltonians, their Eq.~(23) and Fig.~2 describe a sum of quasi-local Lindbladian terms with spatial tails. Exact Gibbs stationarity in that broader class is compatible with the strict pair-support restriction of Theorem~\ref{thm:rigidity}; the present theorem excludes neither that sampler nor quasi-local Gibbs sampling generally.

Boundary-driven obstructions~\cite{carlen} have different bath-support and ergodicity hypotheses. Frustration-free stabilization includes noncommuting Gibbs examples~\cite{johnson}, ruling out a blanket statement that noncommuting Gibbs states cannot be locally stabilized. Recent stationarity-based Hamiltonian learning with a prescribed quasi-local Gibbs sampler~\cite{yang} does not assert exclusion over the full strictly pair-local map space. Strict support, quasi-local tails, and the support of the target Hamiltonian must remain distinct.

The inspected sources did not identify the exact all-finite generic pair-local theorem stated here. This is a provisional comparison, not proof of priority. The argument's scientific content remains the explicit finite evidence and its mathematical transfer, irrespective of whether a wider literature search further narrows the novelty claim.

\section{Verification and reproducibility}\label{sec:verification}
The evidence package preserves the Original, DRE1, and DRE2 scientific source and result files unchanged. The November drafting pass rechecked their identities and reported historical computations. The December version additionally contains two new fixed-input implementations and their per-case receipts. All three prescribed rank minors (923, 959, 995), all five cone witnesses, all four prescribed rational energy controls, and the scalar embedding inequalities passed.

For the rank checks, the physical one-site and adjacent-pair action and canonical tensor support are assembled anew. The implementation verifies the dimensions and the nonzero Hamiltonian null direction exactly. At 160-bit Arb precision, validated transposed solves and direct determinant enclosures certify nonsingularity of the unchanged true-Gibbs minors; the historical trace-dual norm ceilings also pass. A separate archival audit matches every selected matrix entry to the saved data. For the cone checks, the independent support constructions agree on all coherent labels and all active edge labels, including the boundary cases. The new verifier consumes the saved correction indices and omitted rows, uses a 192-bit validated solve and complex Hermitian LDL, and checks the original strict Gram and norm bounds without floating-point QR. The four energy jumps are reconstructed from their frozen integer numerators and denominator, not from newly selected eigenvectors. The reproduced bulk6 inverse and coefficient bounds feed the exact rational perturbation calculation.

The computational trust base includes exact integer and rational arithmetic, Arb/Python-FLINT (python-flint 0.9.0, FLINT 3.6.0), validated matrix-exponential and solve semantics, and the new support and positivity implementations. The historical Original/DRE1 residual bounds retain their stated IEEE-754 assumptions. The new numerical implementations do not import the historical indexing routines, but share the frozen scientific choices, mathematical conventions and trusted interval arithmetic library. This is independent implementation-level reproduction, not external peer review or proof-assistant formalization.

All four fixed-scope scientific reproduction gates are satisfied by the new receipts. The new entry points explicitly reject failed premises; rejection tests under normal and optimized Python verify failures with nonzero exits, including invalid frozen data, singular solves and false strict bounds. The earlier manifest checkers remain identity-only software and do not themselves certify the matrices. Deterministic figure generation reads declared data, not newly optimized parameters. The package's versioned verification directory, claim ledger and reproduction plan identify the reproducible commands and receipt hashes. A failed scientific gate on a future rerun quarantines the dependent claims; no new optimization or relaxed tolerance substitutes for the required witness. The conditional mathematical scope and computational trust boundary are unchanged.

\section{Discussion}\label{sec:discussion}
Conditional on its finite certificates, the theorem identifies a rigid exact-stationarity regime: generic nearest-neighbor Gibbs targets on finite chains of at least five qubits admit no pair-local annihilating map beyond their Hamiltonian commutator, within the full Hermiticity-preserving, trace-annihilating space. The positive-generator consequence requires no detailed balance and permits overlapping baths. Its control assumption is nevertheless specific: $K$ must be a sum of single-site and adjacent-pair terms, while each individual jump must be supported inside one adjacent pair.

The four-site examples show a different obstruction. Positivity can exclude every active dissipative direction even when hundreds of indefinite stationary directions remain. Their auxiliary-passivity margins provide useful finite-target inequalities once noise and local strength budgets are specified. No uniform conditioning or temperature-independent numerical constant follows from either result.

The extension to larger fixed range remains conditional on new boundary-aware finite witnesses. Appendix~\ref{app:range} gives the count and the remaining premise. At range three, a seven-site bulk core is dimensionally insufficient; an eight-site core is only eligible, not certified. Blocking qubits does not supply an unconstrained generic physical nearest-neighbor Hamiltonian family. The achieved result is therefore the range-two theorem and the five scoped positive-cone constructions, rather than a solution of an arbitrary-range thermalization obstruction.

\appendix
\section{Arithmetic evidence for the finite menu}\label{app:arithmetic}
For the six- and seven-site witnesses, the Original/DRE1 Taylor representation has the form
\begin{equation}\label{eq:taylor}
T_{300}=D^{-1}\sum_s q_sP_s,\qquad
D=10^{300}300!,\quad q_s\in\mathbb Z.
\end{equation}
Exact Horner arithmetic evaluates the polynomial. Every intermediate is a polynomial in $H$, so symmetrized multiplication agrees with ordinary multiplication; anticommuting Pauli products cancel. Bounds $\beta\sum_s|h_s|\le38,46$ and the exact scalar checks
\begin{equation}\label{eq:tail}
\frac{3^{38}38^{301}}{301!}<10^{-60},\qquad
\frac{3^{46}46^{301}}{301!}<10^{-60}
\end{equation}
control the exponential tail. The checks $q_0\ge D$ and $\max_s|q_s|\le2q_0$ yield normalized Pauli-coefficient error below $4\times10^{-60}$.

For an $m\times m$ selected minor and candidate inverse, the dot-product budget uses
\begin{equation}\label{eq:gammafloat}
u=2^{-53},\qquad \gamma_m=\frac{(2m+4)u}{1-(2m+4)u}.
\end{equation}
The stored end and bulk inverse residuals before rounding allowance are about $6.814\times10^{-8}$ and $6.021\times10^{-7}$. The inverse infinity norms are about $1.459\times10^8$ and $1.215\times10^9$. Rounding, conversion, tail, and a one-percent slack produce the final bounds $0.000505507203$ and $0.003845308460$, both well below one. These are a posteriori nonsingularity certificates under round-to-nearest, the stated dot-product bounds, correct integer-ratio conversion, and no harmful overflow or underflow.

DRE2 instead constructs true Gibbs coefficient balls by matrix exponentiation, uses the preserved selected minor indices, and validates a transposed solve at 160 bits. Its three saved outputs have status \texttt{CERTIFIED}. The differing arithmetic paths reduce dependence on the Taylor procedure but not on the shared support map. The December independent physical-map replay again encloses the same minors, with nonzero determinant balls and validated solves. Numerical singular-value thresholds and sampled direct-map agreement are diagnostics only. None is promoted to a proof of rank.

\section{Algebra and interval validation for cone witnesses}\label{app:cone}
The omitted coherent rows are the nonzero Hamiltonian directions shown in Table~\ref{tab:omitted}. Pauli strings use the full finite block, ordered left to right. The selected $J$ lists are distinct in-range coordinates and exclude the identity. Their complete lists remain in the corresponding historical result JSON files.

\begin{table}[tb]
\centering\small
\caption{Coherent-correction dimensions and the omitted Hamiltonian row. The nonzero coefficient makes the omitted equality follow exactly from the retained equations.}\label{tab:omitted}
\begin{tabular}{lrrr}
\toprule
Case & $r$ & Omitted Pauli & Coefficient\\
\midrule
isolated4 & 38 & $IIIX$ & $-1$\\
warm4 & 38 & $IIIX$ & $-1$\\
left5 & 47 & $IIIXI$ & $-1$\\
right5 & 47 & $IIIIX$ & $4$\\
bulk6 & 56 & $IIIIXI$ & $4$\\
\bottomrule
\end{tabular}
\end{table}

For a Hermitian $G$, its real representation
\begin{equation}\label{eq:realblock}
R(G)=\begin{pmatrix}\operatorname{Re}G&-\operatorname{Im}G\\
\operatorname{Im}G&\operatorname{Re}G\end{pmatrix}
\end{equation}
has each eigenvalue of $G$ twice. Positive interval-enclosed LDL pivots of $R(G_{\rm active}-\mu I)$ establish the active margin. The same procedure for $R(qI+Q)$ and $R(qI-Q)$ proves the norm bound. The December replay uses a separate complex Hermitian interval LDL implementation on $G_{\rm active}-\mu I$ and $qI\pm Q$ and reproduces every declared threshold. The largest stored seed correction in Pauli $\ell^1$ norm is below $9\times10^{-13}$. Approximate optimization statuses, including \texttt{optimal\_inaccurate}, are not used as proof.

The equality $G_{ba}=\overline{G_{ab}}$ follows by taking adjoints in Eq.~\eqref{eq:gram}; the exact coherent constraints and Eq.~\eqref{eq:halo} establish zero inactive rows. These identities are required before interval LDL is interpreted as a positive-cone proof. An interval that merely contains zero cannot establish an exact equality.

The distinction between a dyadic seed, a validated enclosure, and the exact corrected observable is essential. The seed is explicit finite data; the target Gibbs coefficients are generally not dyadic; Eq.~\eqref{eq:qexact} defines the exact witness in terms of them. Replacing that exact solution by a floating center need not preserve its coherent constraints. Similarly, deleting its nonzero identity coefficient changes the norm problem, even though all drift expressions are invariant under an identity shift.

\section{Uniform finite-exterior estimates}\label{app:embedding}
For $H(s)=H_B+H_{\rm out}+sV$, the normalized Gibbs state satisfies
\begin{equation}\label{eq:gibbsderiv}
\begin{aligned}
\rho'(s)={}&-\beta\int_0^1\rho(s)^t V\rho(s)^{1-t}\,dt\\
&+\beta\rho(s)\Tr[\rho(s)V].
\end{aligned}
\end{equation}
Schatten H\"older bounds the integrand's trace norm by $\norm{V}_\infty$; the second term has the same bound after its factor $\beta$. Integrating over $s\in[0,1]$ gives a global trace-norm displacement at most $2\beta\norm{V}_\infty$. Partial trace is contractive and the unperturbed Gibbs state factors, proving Eq.~\eqref{eq:gibbsperturb}.

For marginal displacement $\epsilon$, each coherent matrix entry changes by at most $2\epsilon$. With $r=56$, $M=2668$, and $L=121/10$, the correction block changes in infinity norm by at most $2r\epsilon$. If $2rM\epsilon<1$, its inverse is controlled by a Neumann bound. Starting from the exact reference witness, the additional coefficient correction satisfies
\begin{equation}\label{eq:delta}
\delta_1\le\frac{2rML\epsilon}{1-2rM\epsilon}.
\end{equation}
Each active Gram entry changes by at most $2L\epsilon+2\delta_1$. Since its size is at most 15, the spectral loss is at most
\begin{equation}\label{eq:gramloss}
30(L\epsilon+\delta_1).
\end{equation}
At $\epsilon=10^{-12}$ the exact rational values used for these upper estimates are
\begin{equation}\label{eq:exactembedding}
\begin{aligned}
2rM\epsilon&=\frac{4669}{15625000000},\\
\delta_1&\le\frac{51359}{14204541210},\\
30(L\epsilon+\delta_1)&\le
\frac{51359171874948641}{473484707000000000000}.
\end{aligned}
\end{equation}
The December scalar replay checks these rational inequalities using the independently reproduced bulk6 inverse, coefficient and Gram bounds, and yields Eq.~\eqref{eq:embedmargin}.

\section{The conditional higher-range bridge}\label{app:range}
For interval range $R$, canonical strings must contain an $A$ factor and have nonidentity superoperator endpoints on their minimal interval. At length $\ell\ge2$, the count is
\begin{equation}\label{eq:al}
a_\ell=225\,16^{\ell-2}-9\,4^{\ell-2}.
\end{equation}
Thus the internally supported dimension on $w\ge R$ sites is
\begin{equation}\label{eq:dr}
d_R(w)=12w+\sum_{\ell=2}^R(w-\ell+1)a_\ell.
\end{equation}
A full halo of $R-1$ sites contributes at one end
\begin{equation}\label{eq:br}
b_R=\sum_{\ell=2}^R\left[60\,16^{\ell-2}-(9\ell+6)4^{\ell-2}\right].
\end{equation}
For a shorter halo, retain only crossing strings within the available exterior. The structural injectivity argument in Lemma~\ref{lem:injectivity} extends by testing all $R$-interval observables.

Fix $w\ge R+1$. If nearest-neighbor Hamiltonians supply maximal-rank thermal windows for every halo depth $t=0,\ldots,R-1$ on one side and full depth $R-1$ on the other, reflection supplies the opposite boundaries. Separate embedding, analytic genericity, and overlap matching then give the corresponding generic theorem for $N\ge w+2(R-1)$. This is a conditional reduction; its witness premise is not established here for $R\ge3$.

For $R=3$, $d_3(w)=3792w-7344$ and $b_3=864$. A seven-site bulk core has 20,928 coordinates but only 16,383 traceless equations, so maximal rank up to one kernel direction is impossible. At $w=8$, the bulk dimension is 24,720 with 65,535 equations. The required boundary menu occupies 10, 11, and 12 physical qubits, with dimensions 23,856, 24,576, and 24,720. Eligibility by counting is not existence of a certificate. No such matrix computation was performed for this draft.

\clearpage
\balance
\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}